\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.05in,top=1in,bottom=1.04in,footskip=.43in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,longtable,calc}
\usepackage{enumitem}
\usepackage{titlesec}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{132D44}
\definecolor{linkblue}{HTML}{135A80}
\hypersetup{colorlinks=true,urlcolor=linkblue,linkcolor=linkblue,
  pdfauthor={Joshua Nunley},pdftitle={Routing is optimal for two-stage multiple unicast}}
\titleformat{\section}{\large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 2pt}{3pt}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\setlist{leftmargin=*,itemsep=1.5pt,topsep=2pt}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Routing is optimal for two-stage multiple unicast\par}
\vspace{6pt}
{\large Joshua Nunley\par}
{\small Research preprint\enspace$\cdot$\enspace v0.3.0\enspace$\cdot$\enspace First version 18 December 2026\par}
\end{center}
\begingroup
\small
\leftskip=1em \rightskip=1em
\textbf{Abstract.} Each source holds one message for each sink. Sources send to relays, then relays send to sinks. The schedule and finite alphabets are fixed and there is no extra side information. We show that any code correct on the full product of inputs admits fractional routing through the same relays within each directed link budget, even for nonlinear codes. This also rules out a coding advantage in two synchronous stages on an undirected network with shared edge budgets. If joint recovery succeeds on a fraction \(\rho>0\) of inputs, a single routing loses at most \(\log(1/\rho)\) in total at each source and each sink simultaneously. The coefficient one is sharp. For independent noisy links we give a separate converse exponent, exact for a common source or sink, and a routing theorem for conditional mutual information. All the theorems are proved in Lean.\par
\textbf{AI disclosure.} OpenAI Codex contributed substantially to the mathematics, formalization, software, writing and review. Claude (Anthropic) formalized the results on noisy links, graph schedules and limiting rates in Lean (26 of 62 modules), working from written proofs by OpenAI Codex (GPT-6), which also wrote the remaining modules. The proofs of Theorem 5 and of the matching bound in Section 10 in this version are by Claude. Independent human review is outstanding. See \href{https://github.com/joshnunley/two-stage-unicast/blob/v0.3.0/releases/v0.3.0/verification/AI_USE.md}{the contribution record}.\par
\href{https://github.com/joshnunley/two-stage-unicast/tree/v0.3.0/releases/v0.3.0/verification}{Companion v0.3.0 with Lean files and verification instructions.}\par
\endgroup
\section{1. What two stages permit}

In multiple unicast each message has one intended recipient. A relay may combine the messages reaching it. A routing can only pass on parts of the original messages. Coding can help in general, including in undirected networks. How much interaction does that require?

\textbf{Theorem 1.} If a noiseless two-stage code in the model of Section 2 is correct on every input, there is a fractional routing of the same messages through the same two stages. On every directed link in each stage the load is at most the logarithm of the size of its transmission alphabet, in the units used to measure the messages.

The issue arises when demands share endpoints. For a matching of sources to sinks the available two-stage paths for distinct demanded pairs share no link, so separate single-pair flow arguments suffice. Allowing many destinations per source and many sources per sink couples both layers.

\textbf{Theorem 2.} Fix the finite layers, nonnegative message rates and nonnegative link capacities. If these demands admit no fractional routing, there exists \(c>0\) such that for every positive integer block length \(n\) and every noiseless two-stage code with log message sizes at least \(n\) times their rates and log link sizes at most \(n\) times their capacities, \[
       \Pr[\text{all messages decoded correctly}]\le e^{-cn}
\] on independent uniform messages. The constant is uniform over the alphabet choices and local operations. It may depend on the layers, rates and capacities.

The \href{https://github.com/breadslightlystale/network-coding-gap/blob/5be5d504f8141327187381a30e135dbffcb29e7e/Network.tex\#L279}{question in Appendix A of Network v0.1} asks whether two stages can give an advantage of order \(\log M/\log\log M\) with \(M\) endpoints. Theorem 1 gives an upper bound of one. That question appears in an AI-generated draft. Our derivation uses none of its claims. We make no priority claim.

\section{2. Model and price inequalities}

Let \(S,R,T\) be finite sets of sources, relays and sinks, respectively, with \(R\) nonempty. All alphabets are finite and nonempty. A missing link or a missing demand has a one-element alphabet. Multiple messages on the same ordered pair can be grouped in a product. Write \[
 x_{st}=\log|X_{st}|,\qquad a_{sr}=\log|A_{sr}|,\qquad b_{rt}=\log|B_{rt}|.
\] No field or common alphabet is assumed. We use natural logarithms, so rates and losses are in nats unless specified otherwise. Changing units scales all three arrays by the same factor.

\subsection{Codes and routings}

Each stage consists of simultaneous point-to-point transmissions. No transmission can depend on another in the same stage. The input is an arbitrary array \(w\) with \(w_{st}\in X_{st}\). A code consists of the following fixed functions.

\begin{itemize}
\tightlist
\item
  Source \(s\) sends \(F_{sr}(w_{s,*})\in A_{sr}\) to relay \(r\).
\item
  Relay \(r\) sends \(G_{rt}((F_{sr}(w_{s,*}))_{s\in S})\in B_{rt}\) to sink \(t\).
\item
  Sink \(t\) applies \(H_t\) to the tuple received from the relays. Its desired output is \((w_{st})_{s\in S}\).
\end{itemize}

An exact code always succeeds. A fractional routing assigns real amounts \(u_{str}\ge0\) satisfying \[
  \sum_r u_{str}=x_{st},\qquad
  \sum_t u_{str}\le a_{sr},\qquad
  \sum_s u_{str}\le b_{rt}.
\] The two link inequalities are separate. The load of a zero-capacity link is therefore zero. A routing is a real-valued flow certificate. It need not send whole symbols in a single use.

\subsection{What it suffices to count}

Choose nonnegative link prices \(p_{sr},q_{rt}\) and nonnegative demand prices \(d_{st}\) satisfying \[
           d_{st}\le p_{sr}+q_{rt}\qquad\text{for every }s,r,t. \tag{1}
\] Each unit sent along a path costs at least its demand price. Thus any fractional routing implies \[
         \sum_{s,t}d_{st}x_{st}\le
           \sum_{s,r}p_{sr}a_{sr}+\sum_{r,t}q_{rt}b_{rt}. \tag{2}
\] Write this as \(d\cdot x\le p\cdot a+q\cdot b\). Section 4 proves that testing nonnegative integer prices suffices for the converse. The use of integer prices lets us turn each test into a counting problem.

\subsection{Why individual cuts are insufficient}

Measure this example in bits. Take two sources \(A,C\), three relays \(1,2,3\) and sinks \(a,b\). The unit links are \(A\to1,2\), \(C\to2,3\), \(1\to a,b\), \(2\to a\) and \(3\to b\). Demand one unit each on \(Aa,Ab,Ca\). For a source subset \(P\) and sink subset \(Q\) the minimum cut separating them sums, over relays, the smaller of the number of links from \(P\) and the number into \(Q\). This gives at least one for singleton pairs, two if just one subset has size two and the other one, and three for the full sets. All ordinary directed cut inequalities hold.

Give price one to \(A\to1\), \(2\to a\) and all absent links. Give the remaining links price zero. Set \(d=1\) on each demand and zero on \(Cb\). Every demanded path costs at least one. The available capacity has total price two against demand price three, so exact coding is impossible.

\section{3. Recording the right copies}

Fix integer prices as in (1). Take \(d_{st}\) independent copies of \(w_{st}\), indexed by \(0\le i<d_{st}\). For each source \(s\), assemble rows \(W_s(i)\) by taking copy \(i\) of each entry. Pad missing entries with fixed public symbols. Fix a public row \(Z_s\) for every source.

\textbf{First record.} For link \(sr\) store exactly the \(p_{sr}\) symbols \[
               F_{sr}(W_s(i)),\qquad 0\le i<p_{sr}.
\]

\textbf{Second record.} For every sink \(t\) and index \(j\ge0\) form a hypothetical input \(V(t,j)\). At source \(s\) use row \(W_s(d_{st}-1-j)\) if \(j<d_{st}\) and row \(Z_s\) otherwise. For link \(rt\) store the relay output to \(t\) on input \(V(t,j)\) for exactly \(0\le j<q_{rt}\).

The hypothetical inputs can differ across sinks. We are constructing a mathematical record of a collection of inputs. We can evaluate the fixed maps as often as needed for this purpose.

\textbf{Reading backwards.} Fix \(t,j\). A relay output to this sink is either in the second record or has \(j\ge q_{rt}\). In the latter case each source with \(j<d_{st}\) uses the row at index \[
                0\le d_{st}-1-j < p_{sr}
\] by (1). Its transmission to this relay is in the first record. Every other source uses a public row. We can therefore compute the missing relay output. All the recovered outputs to \(t\) are for the same input \(V(t,j)\), so applying \(H_t\) gives the desired column.

\textbf{Example.} Take one path with \(d=5\), \(p=2\), \(q=3\). As \(j\) increases, the first three reads use stored relay outputs. The last two can use the stored source transmissions. For a different source the row index may differ at the same \(j\).

For copy \(i\) of entry \(st\), take \(j=d_{st}-1-i\). Its recovery proves that the two records together give an injection. Counting yields \[
        \prod_{s,t}|X_{st}|^{d_{st}}
          \le \prod_{s,r}|A_{sr}|^{p_{sr}}\prod_{r,t}|B_{rt}|^{q_{rt}} .
\] Taking logarithms proves (2). No alphabet operations or distributional assumptions were used.

\section{4. From the inequalities to routing}

\subsection{Sufficiency of the tests}

Consider the set \(K\) of pairs of load arrays obtained by splitting each \(x_{st}\) arbitrarily among the relays, initially ignoring capacity constraints. It is a nonempty compact convex set, the linear image of a product of closed simplices. We seek an intersection with the coordinatewise lower orthant \[
               L=\{(a',b'):a'\le a,\ b'\le b\}.
\] If they are disjoint, strict separation gives a linear functional with its infimum on \(K\) strictly above its supremum on \(L\). All coefficients \(p,q\) must be nonnegative since each coordinate in \(L\) is unbounded below. The supremum is \(p\cdot a+q\cdot b\). To minimize over \(K\) send every demand through a cheapest relay, so the infimum is \(d\cdot x\) for \(d_{st}=\min_r (p_{sr}+q_{rt})\). This contradicts (2) for real prices.

For any real violation of (2), multiply all prices by a common positive integer \(k\) and round each up. Inequality (1) survives because \(\lceil u+v\rceil\le\lceil u\rceil+\lceil v\rceil\). The gap grows at least as \(k\) times the original gap minus the sum of the link capacities. For large \(k\) an integer violation remains. Section 3 rules this out, proving Theorem 1.

\subsection{A two-stage schedule on one graph}

Take a fixed schedule of two successive rounds with simultaneous transmissions within each round. A vertex starts with its own messages, may retain arbitrary local memory and may use everything it knows after round one in round two. Senders, recipients and transmission alphabets are fixed independently of the messages. Make three copies of the vertex set. Place its first transmissions between the first and middle copies, and its second transmissions between the middle and last. Bundle parallel transmissions by ordered pair. For each vertex add a link to its next copy at each stage, large enough to transmit its entire local state. Only finitely many states are reached because the input is finite. These links represent storage. The construction also covers a vertex with several demands as sender and receiver.

Apply Theorem 1 and identify the copies, removing storage steps. The resulting fractional paths respect the actual directed budgets in each stage. A load through a bundle splits over its parallel links within their individual budgets. For rates in symbols per block position divide by the block length and by the log of the alphabet size. On an undirected edge require the sum of the directed transmission budgets over both directions and both stages to fit its shared capacity. Summing the corresponding loads then respects that capacity. Locally held requests need no transmission, and cycles can be erased. This gives the two-stage answer in Section 1. An arbitrary number of transmissions that depend successively on one another cannot be grouped into a single simultaneous stage.

\subsection{A sharp threshold for directed layers}

In three stages the directed example of \href{https://www.cs.ubc.ca/~nickhar/papers/Gaps/TR964.pdf\#page=4}{Harvey, Kleinberg and Lehman, Section 3} gives an arbitrarily large gap. Source \(i\) sends its bit to \(u\) and along a private three-link chain to each sink other than \(i\). Vertex \(u\) sends the XOR of all bits over one unit arc to \(v\), which sends it on to all sinks. Each sink recovers its own bit. Every directed route for a requested pair must use the common arc. Subdividing the side links here puts the example in three strict layers of transmissions. This comparison concerns directed networks only.

\section{5. What if the code makes errors?}

Let \(\rho\) be the fraction of input arrays on which the entire collection of sinks succeeds. This is the probability of joint success on independent uniform messages. For integer prices as in (1) and any positive integer \(m\) strictly larger than every \(d_{st}\) we will prove \[
      \rho \le \exp\left(\frac{p\cdot a+q\cdot b-d\cdot x}{m^{|S|}}\right). \tag{3}
\] The injection above uses several hypothetical inputs. A code might fail on some of them. To find many arrays on which all required reads work, we use an elementary product inequality.

\subsection{A rectangle of successful inputs}

For each source \(s\) choose a list of \(m\) independent uniform rows in \(Y_s=\prod_t X_{st}\). The lists are independent across sources. Repetitions are allowed. Call a table of lists good if every way of selecting one row per source gives a successful input. Then \[
                      \Pr[\text{good table}]\ge \rho^{m^{|S|}} . \tag{4}
\] This is the complete multipartite case of the Sidorenko inequality. See \href{https://ywigderson.math.ethz.ch/math/static/HypergraphSidorenko.pdf}{Wigderson\textquotesingle s exposition}. Here is the short argument with the different source alphabets allowed.

Initially use just one random row per source. Expand the sources one at a time into lists of \(m\) random rows. At each step require success for every choice from all lists already expanded. Suppose the next source is \(s\). Condition on all data except its row and write \(z\) for the conditional probability of meeting the current requirement. For a list of \(m\) new rows at \(s\), the probability of meeting the expanded requirement is \(z^m\) under this conditioning. By convexity its average is at least the \(m\)th power of the previous probability. Iteration gives (4).

\subsection{A record with unused entries}

For a good table, form the two records of Section 3 using the actual rows at indices \(0,\ldots,m-1\) and repeating the last row thereafter. Use that last row for \(Z_s\). Store separately all entries at indices \(i\ge d_{st}\) of coordinate \(st\) in its list. These include every last row. All the hypothetical inputs now succeed by the definition of a good table. The same recovery argument reconstructs every unrecorded entry.

\section{6. A strong converse}

There are \(\prod_{s,t}|X_{st}|^m\) tables. The good ones inject into a set of size \[
  \prod_{s,t}|X_{st}|^{m-d_{st}}
      \prod_{s,r}|A_{sr}|^{p_{sr}}\prod_{r,t}|B_{rt}|^{q_{rt}} .
\] Divide by the number of tables and use (4). This gives \[
        \rho^{m^{|S|}}\le \exp(p\cdot a+q\cdot b-d\cdot x),
\] which proves (3), including when the success probability vanishes.

\subsection{Uniformity over the choice of code}

Fix nonnegative demand rates \(x^*\) and link capacities \(a^*,b^*\). Suppose they admit no routing. By Section 4 there exist nonnegative integer prices satisfying (1) with \[
        \Delta=d\cdot x^*-p\cdot a^*-q\cdot b^*>0.
\] Fix \(m\) as in (3), for example \(1+\sum_{s,t}d_{st}\). At block length \(n\) allow arbitrary finite alphabets with log sizes \[
                 x\ge nx^*,\qquad a\le na^*,\qquad b\le nb^*.
\] Applying (3) yields \(\rho\le e^{-cn}\) with \(c=\Delta/m^{|S|}>0\). The prices and \(m\) do not depend on \(n\). This proves Theorem 2. A strictly positive gap also persists under sufficiently small changes of the target rates and budgets.

Section 7 gives a stronger bound needing no auxiliary list length. The list construction remains useful for Section 11.

\subsection{Two consequences}

Two further observations connect these statements to asymptotic coding. A random choice of local functions independent of the inputs obeys the same success bound by conditioning on the randomness, provided each choice respects the two layers and budgets. In the opposite direction, a fractional routing can serve its rates asymptotically by splitting sufficiently long bit strings. For a block of size \(n\) send \(\lfloor n u_{str}/\log 2\rfloor\) bits along path \(str\). Summing preserves both link constraints. Each message loses fewer than \(|R|\) bits from the rounding. The rounding loss per position tends to zero. Conversely, if normalized rates converge and the limiting rates violate a price test strictly, the same test retains a positive gap for all sufficiently large blocks. Thus fractional routing characterizes the limiting rate region for vanishing joint error under these conventions.

\section{7. One budget per endpoint}

The preceding injection generalizes directly to noisy links in Section 11. For noiseless links we can get a much better exponent by tracking entropy on the successful inputs.

For demands \(x\) and budgets \(a,b\) let \(\delta(x;a,b)\) be the least \(g\ge0\) for which some array \(0\le z\le x\) satisfies \[
    \sum_t z_{st}\le g\quad(\text{each }s),\qquad
    \sum_s z_{st}\le g\quad(\text{each }t)
\] and \(x-z\) admits a fractional routing. Dropping all messages is feasible. The variables \(z\) and all routed amounts lie in closed boxes bounded by the demands, and the maximum endpoint loss is continuous on the resulting compact feasible set. Thus the minimum exists. Equivalently this is distance to the routing region in the norm given by the largest absolute row sum or absolute column sum, taking absolute values before summing. Indeed, trim each routed demand to at most \(x_{st}\) by removing excess path flow. No link load or absolute coordinate discrepancy increases. In particular \(\delta=0\) exactly for routable demands.

\textbf{Theorem 3.} On independent uniform messages, every two-stage noiseless code satisfies \[
                  \rho\le \exp(-\delta(x;a,b)).                 \tag{5}
\] If \(\rho>0\), one routing loses at most \(\log(1/\rho)\) in total at each source and each sink simultaneously. In bits, success on half the inputs costs at most one bit per endpoint. At block length \(n\) with the rates of Section 6 the exponent is at least \(n\delta(x^*;a^*,b^*)\) by scaling and monotonicity. To see the monotonicity, trim any larger demands to the smaller ones, first reducing their losses and then their routed amounts as necessary. Increasing link budgets preserves feasibility, and scaling the flows and losses scales the optimum. Since every individual loss is bounded by its row total, this implies the coordinatewise \emph{extremely strong converse} criterion of \href{https://arxiv.org/pdf/1706.08172\#page=10}{Kosut and Kliewer, Proposition 2} with constant one for this model. Use the same log base on both sides and measure the rate shortfall in the maximum coordinate norm.

\textbf{Sharpness.} Take \(k\ge2\) separate source and sink pairs. Each source sends its bit to its own relay. The relay forwards it to every sink except the intended one. All other links have zero capacity. Each sink guesses the missing bit by assuming even parity. All guesses succeed together half the time. For pair \(i\), the only possible first hop goes to relay \(i\), which has no link to sink \(i\). Every routing therefore drops all \(k\) bits, one bit at every endpoint. Repeating with independent blocks gives equality at every block length. The universal coefficient is sharp. A particular network can have a larger exponent.

\textbf{Advice.} If an adviser seeing the inputs can select one of \(M\) fixed two-stage codes to ensure exact recovery, one of those codes works on at least \(1/M\) of the inputs. Thus removing the adviser costs at most \(\log M\) per endpoint, in the same fractional sense.

\subsection{What to prove}

Add one relay with incoming and outgoing links each of capacity \(g\). Removing its flow is exactly the allowed loss. By Section 4 the requisite integer tests are (1) together with \(d_{st}\le u_s+v_t\), where \(u,v\) are the nonnegative integer prices on the added links. With \(U=\sum_s u_s\) and \(V=\sum_t v_t\), we must prove \[
         d\cdot x\le p\cdot a+q\cdot b+(U+V)g.                 \tag{6}
\]

\section{8. Accounting for dependence}

We prove (6) in a form that will also cover noisy channels. All random variables below have finite alphabets. Consider any joint law of message cells \(X_{st}\), first outputs \(Y_{sr}\) and second outputs \(Z_{rt}\). In this section \(X\) denotes the random array. Require only that \(Z_{*,t}\) determines \(X_{*,t}\) for each \(t\). Write \(X_s=X_{s,*}\) and \(R_s=(X_s,Y_{s,*})\). In entropy expressions \(R\) denotes the tuple of these rows. Suppose \[
\begin{aligned}
 x_{st}&\ge H(X_{st}),\\
 m_{sr}&\ge H(Y_{sr}\mid X_s), & a_{sr}+m_{sr}&\ge H(Y_{sr}),\\
 l_{rt}&\ge H(Z_{rt}\mid Y_{*,r}), & b_{rt}+l_{rt}&\ge H(Z_{rt}),
\end{aligned}
\] with \(a,b\ge0\). Define the following quantities, all nonnegative by subadditivity and conditioning, \[
\begin{aligned}
 C&=\sum_s H(R_s)-H(R),\\
 D_s&=\sum_t x_{st}+\sum_r m_{sr}-H(R_s),\\
 E_t&=\sum_r l_{rt}-H(Z_{*,t}\mid R).
\end{aligned}
\]

For instance \(H(R_s)\le\sum_t H(X_{st})+\sum_r H(Y_{sr}\mid X_s)\), and \(R\) determines all relay observations.

\textbf{Entropy lemma.} Equation (6) holds with \(g=C+\sum_sD_s+\sum_tE_t\). In particular we may take the larger budget \[
           G=\sum_{st}x_{st}+\sum_{sr}m_{sr}+\sum_{rt}l_{rt}
                         -H(X,Y,Z).                            \tag{7}
\] This follows since \(\sum_t H(Z_{*,t}\mid R)\ge H(Z\mid R)\).

For Theorem 3 take the uniform law on successful inputs, assuming \(\rho>0\). Use log alphabet sizes and \(m=l=0\). The outputs are deterministic. The joint entropy is \(\sum_{st}x_{st}+\log\rho\), so \(G=-\log\rho\).

\subsection{Charges at source s}

Let \(K_s(i)\) consist of the outputs \(Y_{sr}\) with \(p_{sr}>i\). For \(0\le i<d_{st}\) set \[
 h_{st}(i)=
 \begin{cases}
 H(X_{st}\mid K_s(i),R_{-s})&i<u_s,\\
 H(X_{st}\mid K_s(i))&i\ge u_s .
 \end{cases}
\] Here \(R_{-s}\) denotes all rows except \(s\). For each fixed \(s,i\) we claim \[
 \sum_{t:d_{st}>i}(x_{st}-h_{st}(i))
       \le \sum_{r:p_{sr}>i}a_{sr}+D_s+\mathbf{1}_{i<u_s}C .    \tag{8}
\]

\section{9. Reversing the entropy charges}

To prove (8), let \(J\) be \(R_{-s}\) if \(i<u_s\), and a constant otherwise. Extend the sum to all \(t\) by the same definition of \(h\). Each added term is nonnegative. The sum of the entropies is at least \(H(X_s\mid K_s(i),J)\). Also \[
 H(R_s\mid J)\le H(K_s(i))+H(X_s\mid K_s(i),J)+
                         \sum_{r:p_{sr}\le i}m_{sr}.
\] This follows by revealing the selected outputs, then the input, then the remaining outputs. Use \(H(K_s(i))\le\sum_{p_{sr}>i}(a_{sr}+m_{sr})\) and \(I(R_s;R_{-s})\le C\) by subadditivity on the other rows. Rearranging proves (8).

\subsection{Charges at sink t}

Fix \(j\ge0\). A source is active if \(j<d_{st}\). At each active source set \(i=d_{st}-1-j\), \(L_s=K_s(i)\) and \(P_s=X_{st}\). Otherwise set \(L_s=R_s\) and \(P_s\) constant. Write \(L,P\) for the tuples. For \(q_{rt}\le j\), all of \(Y_{*,r}\) is known from \(L\) by (1). Since \(P\) is decoded from \(Z_{*,t}\) and \(P,L\) are functions of \(R\), \[
\begin{aligned}
 H(P\mid L)&\le H(Z_{*,t}\mid L)-H(Z_{*,t}\mid R)\\
           &\le \sum_{r:q_{rt}>j}b_{rt}+E_t .
\end{aligned}
\] The second inequality uses \(l_{rt}\) for a relay whose input is known and \(b_{rt}+l_{rt}\) for the others.

When \(j\ge v_t\), all active \(i<u_s\). For each active source, the conditioning variables in \(h_{st}(i)\) determine all of \(L\) and every \(P\) entry except possibly its own. The chain rule bounds the sum over active sources by \(H(P\mid L)\). When \(j<v_t\), the sum is at most \(\sum_s H(P_s\mid L_s)\le H(P\mid L)+C\). Indeed the excess is the total correlation of the pairs \((P_s,L_s)\) minus that of \(L_s\). Total correlation \(\sum H(R_s)-H(R)\) cannot increase under separate maps of the rows, by conditional subadditivity.

\subsection{Summing}

For source \(s\) use \(0\le i<u_s+V\). For sink \(t\) use \(0\le j<v_t+U\). These ranges cover each required copy once on each side. The \(h\) terms cancel. A link is charged at most its price times its budget. The remaining charges are bounded by \[
        (U+V)C+\sum_s(u_s+V)D_s+\sum_t(v_t+U)E_t\le (U+V)g.
\] This proves (6) and completes the entropy lemma.

\section{10. An exponent for noisy links}

We retain the fixed two-stage schedule and local information of Section 2. Channels have independent randomness across links and independent of the messages. A relay sees the outputs of its incoming channels, and a sink sees the outputs of its incoming channels. Link \(e\) uses a finite memoryless channel \(W_e\) in a single block of \(n\) uses, without feedback within the block. Its full input block is a deterministic function of its source row or relay observations. For each channel use, denote its input and output letters by \(A,B\). Let \(r=x/n\) be the rates of the independent uniform messages. For joint input-output laws \(Q_e\) supported on allowed transitions, write \[
 I_e=I_{Q_e}(A;B),\qquad
 D_e=D(Q_e\Vert Q_{e,A}W_e).
\] Use \(I\) for both layers of link budgets together. The minimization is over all tuples of laws, with no joint realizability constraint.

\textbf{Theorem 4.} For \(n\ge1\) the probability of joint success satisfies \[
       \rho\le\exp\left(-n\min_{(Q_e)}
           \left[\sum_e D_e+\delta(r;I)\right]\right).           \tag{9}
\]

\textbf{Proof.} For positive success condition the entire experiment on success. Take \(Q_e\) to be the law of the input and output at a uniform random coordinate of link \(e\) under this conditioning. Set the budget of that link to \(nI_e\) and its allowance \(m\) or \(l\) in Section 8 to \(nH_{Q_e}(B\mid A)\). Subadditivity and concavity of conditional entropy give the required inequalities. In detail, if \(U\) is the information at the transmitting node and \(J\) is an independent uniform coordinate, then under the conditioned law
\[
 H(B^n\mid U)\le H(B^n\mid A^n)
 \le \sum_{i=1}^n H(B_i\mid A_i)
 = nH(B_J\mid A_J,J)\le nH_{Q_e}(B\mid A).
\]
Also \(H(B^n)\le nH_{Q_e}(B)=nI_e+nH_{Q_e}(B\mid A)\). These bounds do not require independence after conditioning. All columns are decoded under this law, so Section 8 applies.

The relative entropy of the conditioned law of messages and channel outputs from its original law is \(-\log\rho\). The original mass is the uniform message mass times the channel transition probabilities. For link \(e\) the mean negative log transition probability summed over the block is
\[
 n\sum_{a,b:\,Q_e(a,b)>0}Q_e(a,b)\bigl(-\log W_e(b\mid a)\bigr)
 =n\bigl[H_{Q_e}(B\mid A)+D_e\bigr].
\]
The uniform message term contributes \(\sum_{s,t}x_{st}\). Subtracting the conditioned joint entropy of messages and outputs gives \[
                      -\log\rho=G+n\sum_e D_e .
\] Equation (7) gives \(G\ge\delta(x;nI)=n\delta(r;I)\). This proves (9) for positive success, and zero success is immediate.

The allowed laws form a compact product of simplices. Divergence is continuous there by the displayed cross-entropy formula, with zero-mass terms omitted. For two budget arrays, remove flow successively on each overloaded link until its new capacity is met. Every removal only lowers loads on other links. The total removed is at most the sum of absolute capacity changes, which therefore bounds the increase in every endpoint loss. Interchanging the arrays proves continuity of \(\delta\) in budgets. A demand increase can always be discarded, so the same estimate holds for absolute demand changes. The minimum is attained. The exponent is positive outside the routing region at Shannon capacities, since zero divergence on every link forces \(I_e\) at most its capacity.

\subsection{Exact exponent with one source or one sink}

Suppose \(|S|=1\) or \(|T|=1\). Fix nonnegative target rates \(r\). Let the messages be independent and uniform on finite sets whose log sizes divided by \(n\) converge to \(r_{st}\). Binary strings of lengths \(\lceil nr_{st}/\log 2\rceil\) are one example. Let \(P_n^*\) be the largest joint success over all codes. Then \(-n^{-1}\log P_n^*\) converges to the minimum in (9) evaluated at \(r\). For the converse apply (9) at the actual rates. By the estimate above, the minimum changes by at most the sum of the absolute rate changes. The matching bound uses a code for each link.

\textbf{Link codes.} Let \(Q\) be a joint law supported on the allowed transitions of a finite channel \(W\). Put \(I=I_Q(A;B)\) and \(D=D(Q\Vert Q_AW)\), and let \(\varepsilon>0\). For all large \(n\), any set of at most \(e^{n(I-\varepsilon)}\) labels has an encoder into \(A^n\) and a decoder such that every label is decoded correctly with probability at least \(e^{-n(D+\varepsilon)}\).

Indeed let \(V(b\mid a)\) be the conditional law of the output under \(Q\). Call a pair of blocks typical if \(Q(a_i,b_i)>0\) for every \(i\) and \[
 \sum_i\log\frac{V(b_i\mid a_i)}{Q_B(b_i)}>n\Bigl(I-\frac{\varepsilon}{2}\Bigr),\qquad
 \sum_i\log\frac{V(b_i\mid a_i)}{W(b_i\mid a_i)}<n\Bigl(D+\frac{\varepsilon}{2}\Bigr).
\] The means of the summands under \(Q\) are \(I\) and \(D\). For large \(n\) a pair drawn from \(Q^n\) is therefore typical with probability at least \(3/4\). Choose codewords one at a time. Decode to a label on those outputs that are typical with its codeword and not yet assigned to an earlier label. If \((a,b)\) is typical then \(Q_B^n(b)\le e^{-n(I-\varepsilon/2)}V^n(b\mid a)\). The outputs assigned so far thus have probability at most \(e^{-n\varepsilon/2}\le1/2\) under \(Q_B^n\). A pair drawn from \(Q^n\) is typical with an unassigned output with probability at least \(1/4\). Some codeword \(a\) then gives these outputs probability at least \(1/4\) under \(V^n(\cdot\mid a)\). On typical pairs \(W^n\ge e^{-n(D+\varepsilon/2)}V^n\). Every label succeeds over \(W\) with probability at least \(\frac14e^{-n(D+\varepsilon/2)}\), which is at least \(e^{-n(D+\varepsilon)}\) for large \(n\).

This is the upper bound on the correct-decoding exponent of one channel at rate \(I\) in the \href{https://arxiv.org/pdf/1008.1140}{Dueck--Körner formula}. We need it for every label, since the payload on a second link depends on what happened on the first links.

Now fix minimizing laws and an optimal partial routing at \(r\), with path flows \(u\) and losses \(z\). One endpoint sees every demand, so \(\delta=\sum_{s,t}z_{st}\). Let \(\varepsilon>0\). Give path \(str\) a payload set with \(\lfloor e^{n(u_{str}-\varepsilon)}\rfloor\) elements, or one element if this is zero. For large \(n\) the payloads on each link either are trivial or have at most \(e^{n(I_e-\varepsilon)}\) joint values. The payloads of a message embed into its message set, whose log size is at least \(n(r_{st}-\varepsilon)\). Send them through the link codes. The sinks assume that every message lies in the image of its embedding, which holds with probability at least \(e^{-n(\delta+c\varepsilon)-c}\) for a constant \(c\) depending on the numbers of nodes. A trivial payload needs no transmission. Links have independent randomness and the bound for a link holds for every label. Given correct guesses, all link codes succeed with probability at least \(\prod_e e^{-n(D_e+\varepsilon)}\). Let \(\varepsilon\to0\).

For several sources and several sinks, total loss can exceed the maximum endpoint loss. This argument gives no general equality in (9).

\section{11. A reduction for noisy links}

We now allow any finite channel on each link, with no memoryless assumption within the link. The channel randomness and local information satisfy the same conditions as in Section 10. The messages are independent with arbitrary laws.

Fix integer prices satisfying (1). Write \(k_e\) for a link price, either \(p_{sr}\) or \(q_{rt}\). Take a positive integer \(m\) strictly larger than every \(d_{st},p_{sr},q_{rt}\). Let \(b\) be the number of links across both stages. Write \(\rho\) for simultaneous success. We construct a code with one sender and one decoder, using \(k_e\) copies of each channel in parallel. Its data are \(d_{st}\) independent copies of each message. Its joint success is at least \[
                        \rho^{\,m^{|S|+b}} .                  \tag{10}
\]

\subsection{Constructing the code}

Represent each channel by a random function sampled independently of its input. For instance draw one output for every possible input according to its transition probabilities. Call this function a seed. Apply (4) to the source rows and one independent seed per link with their respective laws. The proof uses only independence. A good table has correct decoding for every choice of one row per source and one seed per link.

Take the entries before the cutoffs \(d_{st}\) as data. Draw all other message entries and the last seed of each link as shared randomness \(J\), independently of the data. The last row of every source is entirely in \(J\). Any seeds between a link cutoff and the last index are unused and can be sampled privately for the analysis. For each link the seeds at indices below its price represent the actual channel uses. The encoder and decoder do not inspect these seeds.

\begin{itemize}
\tightlist
\item
  For a first link send the usual inputs from its first \(p_{sr}\) rows.
\item
  For a second link and \(j<q_{rt}\), the encoder knows \(V(t,j)\). It simulates the first links into \(r\) using their last seeds. It sends the resulting relay transmission through the actual second channel.
\item
  To read \(t,j\), the decoder has each second output with \(j<q_{rt}\). For each remaining relay it uses the actual first outputs at the available indices in Section 3. It simulates the first links from padding rows using their last seeds and simulates the second link with its last seed.
\end{itemize}

A read at \(t,j\) picks one row per source and one seed per link. When the second output was stored, the first links into that relay all used spare seeds. Otherwise the first links used actual seeds on active rows and spare seeds on padding rows. The sets of first links into different relays are disjoint, so no link is asked for two seeds in one read. Different reads may share seeds. A good table decodes correctly for every choice, hence for every read. This proves (10) with \(J\) random, and one may fix \(J\) by averaging.

\section{12. Information routed and probability of success}

\subsection{Routing actual mutual informations}

Order the message cells in any way. For a cell \(c=(s,t)\) write \(X_{\prec c}\) for the messages at earlier cells and \(Z_{*,t}\) for the observations at sink \(t\). For a link \(e\) let \(A_e,B_e\) be its input and output in one use of the network. A block of channel uses is one use here. The code need not decode anything.

\textbf{Theorem 5.} Let the rows \(X_s\) of different sources be independent. The messages in one row may depend on each other. The demands \(I(X_{st};Z_{*,t}\mid X_{\prec st})\) have a fractional routing with budgets \(I(A_e;B_e)\). If all messages are independent, then also the demands \(I(X_{st};\widehat X_{st})\) for the estimates \(\widehat X_{st}\) have one. Noiseless links give the actual transmission entropies as budgets.

\textbf{Proof.} We use the notation of Section 8. Set \(a_{sr}=I(A_{sr};Y_{sr})\), \(m_{sr}=H(Y_{sr}\mid X_s)\), \(b_{rt}=I(B_{rt};Z_{rt})\) and \(l_{rt}=H(Z_{rt}\mid Y_{*,r})\), where \(A_{sr},B_{rt}\) now denote channel inputs. Then \(H(Y_{sr})=a_{sr}+m_{sr}\) and \(H(Z_{rt})=b_{rt}+l_{rt}\). Independence of the channels gives \(H(Y_{s,*}\mid X_s)=\sum_r m_{sr}\), \(H(K_s(i)\mid X_s)=\sum_{r:p_{sr}>i}m_{sr}\) and \(H(Z_{*,t}\mid R)=\sum_r l_{rt}\). By Section 4 it suffices to prove the price inequality for integer prices satisfying (1). Let \(P_{st}\) consist of the messages of source \(s\) before the cell \(st\). For \(0\le i<d_{st}\) split the demand as \[
 \bigl[H(X_{st}\mid X_{\prec st})-H(X_{st}\mid P_{st},K_s(i))\bigr]
 +\bigl[H(X_{st}\mid P_{st},K_s(i))-H(X_{st}\mid X_{\prec st},Z_{*,t})\bigr].
\]

\emph{First terms.} Fix \(s,i\). The first term is at most \(I(X_{st};K_s(i)\mid P_{st})\), since \(P_{st}\) is part of \(X_{\prec st}\). Sum over all \(t\) in the given order. The chain rule gives \[
 I(X_s;K_s(i))=H(K_s(i))-H(K_s(i)\mid X_s)\le\sum_{r:p_{sr}>i}a_{sr}.
\]

\emph{Second terms.} Fix \(t,j\). For each source with \(j<d_{st}\) set \(i=d_{st}-1-j\) and \(L_s=(P_{st},K_s(i))\). For the others set \(L_s=R_s\). Let \(L\) be the tuple. By (1), \(L\) determines \(Y_{*,r}\) whenever \(q_{rt}\le j\). The rows \(R_s\) are independent, and \(X_{\prec st}\) and \(L\) are functions of \(L_s\) and the other rows. Hence \[
 H(X_{st}\mid L_s)=H(X_{st}\mid L_s,R_{-s})\le H(X_{st}\mid X_{\prec st},L),
\] and the second term is at most \(I(X_{st};Z_{*,t}\mid X_{\prec st},L)\). Add the same nonnegative quantity \(I(X_c;Z_{*,t}\mid X_{\prec c},L)\) for every other cell \(c\). The chain rule gives \[
\begin{aligned}
 I(X;Z_{*,t}\mid L)&=H(Z_{*,t}\mid L)-H(Z_{*,t}\mid X,L)\\
 &\le\sum_{r:q_{rt}>j}(b_{rt}+l_{rt})+\sum_{r:q_{rt}\le j}l_{rt}-\sum_r l_{rt}
 =\sum_{r:q_{rt}>j}b_{rt}.
\end{aligned}
\] Here we used \(H(Z_{*,t}\mid X,L)\ge H(Z_{*,t}\mid R)\), since \(X,L\) are functions of \(R\).

Sum the first terms over \(i\) and the second terms over \(j\). Each copy \(i\) of a demand appears once on each side, with \(j=d_{st}-1-i\). A link is charged its price times its budget. This proves the first claim. If all messages are independent then \(I(X_{st};\widehat X_{st})\le I(X_{st};Z_{*,t},X_{\prec st})=I(X_{st};Z_{*,t}\mid X_{\prec st})\), so trimming the flows gives the claim for estimates.

\subsection{A second proof of exponential decay}

Take independent uniform messages and \(n\) uses of each fixed finite memoryless channel in a single block without feedback. For rates infeasible at Shannon capacities, choose a strict integer test as in Section 6. Choose \(m\) as in Section 11. Group the parallel copies per use into a product channel \(W\). Write \(C\) for the sum of their capacities. With \(J\) fixed by averaging, the code has \(M\) messages with \(\log M\ge n(C+\Delta)\).

Here is the \href{https://collaborate.princeton.edu/en/publications/arimoto-channel-coding-converse-and-r\%C3\%A9nyi-divergence/}{Arimoto converse argument}. Take \(Q\) to be the product of capacity-achieving output laws. Then \(D_{\rm KL}(W_x\Vert Q)\le C\) for every input \(x\), by additivity. For each factor, mixing its maximizing input law with a point mass has right derivative of mutual information equal to the divergence for that point minus capacity, by differentiating entropy. An output of positive probability for that input but zero under the maximizing law would give positive infinite derivative, contradicting maximality. Hence all the required likelihood ratios are defined on the support of \(Q\). Therefore for some \(\alpha>1\) sufficiently close to one, \[
 \sum_{y:Q(y)>0} W_x(y)^\alpha Q(y)^{1-\alpha}
       \le e^{(\alpha-1)(C+\Delta/2)}
\] uniformly in \(x\), by the derivative at one. The bound multiplies over \(n\) uses. Hölder on decoding set \(D_i\) bounds success for message \(i\) by \(e^{n\eta(C+\Delta/2)} Q^n(D_i)^\eta\), \(\eta=(\alpha-1)/\alpha\). By concavity the average is at most \(e^{n\eta(C+\Delta/2)}M^{-\eta}\). Thus \(\rho\le\exp(-n\eta\Delta/(2m^{|S|+b}))\).

\section{13. Relation to earlier work}

\subsection{Interaction in multiple unicast}

The role of network coding in circuit complexity appears, for example, in \href{https://doi.org/10.4230/LIPIcs.ICALP.2019.10}{Afshani, Freksen, Kamma and Larsen}. For general undirected multiple unicast, \href{https://arxiv.org/pdf/2610.10108\#page=2}{Braverman and He} and \href{https://arxiv.org/pdf/2610.09367}{Zhang, Li and Li} give counterexamples to the proposed equality of coding and routing. Our restriction concerns the number of successive communication stages. A graph with short paths can support codes with many stages, so a diameter bound would be a different hypothesis.

The direct motivation here is \href{https://github.com/breadslightlystale/network-coding-gap/releases/tag/v0.1}{Network v0.1}, an AI research draft dated 13 December 2026. Its \href{https://github.com/breadslightlystale/network-coding-gap/blob/5be5d504f8141327187381a30e135dbffcb29e7e/Network.tex\#L189-L207}{Theorem 2} proposes a general upper bound at bounded depth, of order \(\log M/\log\log M\) at depth two for large endpoint count \(M\). Its \href{https://github.com/breadslightlystale/network-coding-gap/blob/5be5d504f8141327187381a30e135dbffcb29e7e/Network.tex\#L279}{Appendix A} asks whether that order can be achieved in two stages. We obtain a constant of one by recording separate copies for the two link layers. We do not rely on the draft\textquotesingle s proofs or evaluate its lower bound for deeper codes.

\href{https://arxiv.org/pdf/1401.8244v2\#page=4}{Meng and Markopoulou} give a sufficient condition for directed networks using ordered minimum cuts and path families. Their cumulative condition need not hold here. Take two sources with one unit arc each into a single relay. Give it two unit arcs to each of two sinks. For paired demands, each unique individual minimum cut is its source arc. In either order the later source reaches the earlier sink without using that cut.

\href{https://doi.org/10.1109/ISIT63088.2025.11195643}{Vamsi and Thakor} study asymmetric demands on undirected layered graphs, including demand vectors attaining the partition bound for Type-I three-layer networks. Here the restriction is on the timing of operations, and the original physical graph can be arbitrary.

\href{https://arxiv.org/abs/2610.33655}{Liu, Li and Li} give a separate sufficient condition for routing based on pairwise maximum flows among destinations in an undirected network. \href{https://arxiv.org/abs/1905.02805}{Haeupler, Wajc and Zuzic} study completion time over many rounds. \href{https://arxiv.org/abs/1404.4995}{Shomorony and Avestimehr} use concatenated copies of a deterministic network to obtain generalized cut bounds. In Section 3 the number of copies varies with the link or message, and each sink reindexes the source rows to match its own reads.

\subsection{Errors and the role of the layers}

\href{https://arxiv.org/abs/1102.3162}{Langberg and Effros} study the connection between zero error, small error and edge removal. \href{https://arxiv.org/abs/1706.08172}{Kosut and Kliewer} relate exponentially strong converses to edge removal for broader classes of networks. \href{https://authors.library.caltech.edu/records/1vbbj-j4333}{Koetter, Effros and Médard} give a general equivalence for independent memoryless point-to-point channels. \href{https://arxiv.org/abs/2410.07051}{Exponential channel simulation} above capacity also gives the noisy asymptotic bound from Theorem 2. Use a small slack preserving the strict gap, condition on the simulator coins and add the finitely many simulation errors. Section 11 directly compares finite codes.

A relay output here is a function of transmissions computed separately at each source. That fact allows us to reconstruct an unrecorded output by taking different row numbers at different sources. With another relay layer an intermediate function can already mix inputs from many sources. The argument would need a way to supply that function on several different mixtures of rows. The two-stage proof does not provide this.

\section{Verification and sources}

The \href{https://github.com/joshnunley/two-stage-unicast/blob/v0.3.0/releases/v0.3.0/verification/VERIFY.md}{verification guide for v0.3.0} maps the claims to Lean declarations and gives a single replay command. The table lists the main ones. Names are in namespace \texttt{TwoStage}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Theorem 1&\texttt{two\_stage\_routing}\\
Schedules on one graph&\texttt{Schedule.schedule\_routing}, \texttt{Schedule.undirected\_routing}\\
Inequality (3), Theorem 2&\texttt{success\_bound}, \texttt{strong\_converse}\\
Limiting rates&\texttt{rounded\_code}, \texttt{achievable\_iff}\\
Theorem 3&\texttt{sharp}, \texttt{minimum\_loss}, \texttt{endpoint}, \texttt{endpoint\_block}\\
Loss as a distance, sharpness, advice&\texttt{loss\_distance}, \texttt{Parity.sharpness\_block}, \texttt{advice}\\
Theorem 4&\texttt{exponent\_attained}, \texttt{noisy\_exponent}, \texttt{exponent\_pos}\\
One source or one sink&\texttt{exact\_exponent\_source}, \texttt{exact\_exponent\_sink}\\
Inequality (10)&\texttt{parallel\_code}\\
Theorem 5&\texttt{information\_routing}, \texttt{estimate\_routing}, \texttt{noiseless\_routing}\\
Second proof of decay&\texttt{second\_decay}\\
\bottomrule
\end{tabular}
\end{center}

The entropy lemma holds in Lean for arbitrary finite laws. No declaration assumes an entropy inequality or a coding theorem. The examples of Sections 2, 4, 7 and 13 are also checked. The formal proofs follow the text with small differences. In the second proof of decay a tangent line replaces the H\"older inequality, and the bound on the relative entropies at capacity comes from mixing the optimal input with one letter and letting its weight tend to zero. The statements about other papers are not formalized. Finite examples supply no hypotheses to Lean.

\subsection{Sources}

\begin{itemize}
\tightlist
\item
  N. J. A. Harvey, R. D. Kleinberg and A. R. Lehman. \href{https://www.cs.ubc.ca/~nickhar/papers/Gaps/TR964.pdf\#page=4}{Comparing Network Coding with Multicommodity Flow for the k-pairs Communication Problem}.
\item
  P. Afshani, C. B. Freksen, L. Kamma and K. G. Larsen. \href{https://doi.org/10.4230/LIPIcs.ICALP.2019.10}{Lower Bounds for Multiplication via Network Coding}.
\item
  M. Braverman and Z. He. \href{https://arxiv.org/pdf/2610.10108\#page=2}{The Multiple Unicast Conjecture is False}.
\item
  X. Zhang, B. Li and Z. Li. \href{https://arxiv.org/pdf/2610.09367}{Network Coding Can Beat Routing in Undirected Multiple-Unicast Networks}.
\item
  ChatGPT 6.3 Astra. \href{https://github.com/breadslightlystale/network-coding-gap/releases/tag/v0.1}{Near-logarithmic coding advantage with binary messages}. AI research draft, Network v0.1.
\item
  C. Meng and A. Markopoulou. \href{https://arxiv.org/pdf/1401.8244v2}{On Routing-Optimal Network for Multiple Unicasts}. Version 2.
\item
  M. S. Vamsi and S. Thakor. \href{https://doi.org/10.1109/ISIT63088.2025.11195643}{On the Capacity of Undirected Multiple Unicast Layered Networks with Asymmetric Demands}. ISIT 2025.
\item
  B. Haeupler, D. Wajc and G. Zuzic. \href{https://arxiv.org/abs/1905.02805}{Network Coding Gaps for Completion Times of Multiple Unicasts}.
\item
  S. Liu, Z. Li and B. Li. \href{https://arxiv.org/abs/2610.33655}{When Multiple-Unicast Feasibility Is Equivalent to Single-Sink Routability}.
\item
  I. Shomorony and A. S. Avestimehr. \href{https://arxiv.org/abs/1404.4995}{A Generalized Cut-Set Bound for Deterministic Multi-Flow Networks and its Applications}.
\item
  M. Langberg and M. Effros. \href{https://arxiv.org/abs/1102.3162}{Network Coding: Is zero error always possible?}
\item
  O. Kosut and J. Kliewer. \href{https://arxiv.org/abs/1706.08172}{Strong Converses Are Just Edge Removal Properties}.
\item
  R. Koetter, M. Effros and M. Médard. \href{https://authors.library.caltech.edu/records/1vbbj-j4333}{A Theory of Network Equivalence, Part I}.
\item
  Y. Polyanskiy and S. Verdú. \href{https://collaborate.princeton.edu/en/publications/arimoto-channel-coding-converse-and-r\%C3\%A9nyi-divergence/}{Arimoto channel coding converse and Rényi divergence}.
\item
  A. Oufkir, M. X. Cao, H.-C. Cheng and M. Berta. \href{https://arxiv.org/abs/2410.07051}{Exponents for Shared Randomness-Assisted Channel Simulation}.
\item
  Y. Wigderson. \href{https://ywigderson.math.ethz.ch/math/static/HypergraphSidorenko.pdf}{Complete r-partite r-graphs are Sidorenko}.
\item
  Y. Oohama. \href{https://arxiv.org/pdf/1008.1140}{On Two Strong Converse Theorems for Stationary Discrete Memoryless Channels}.
\end{itemize}
\end{document}